\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\title{Counting the topologies on twenty points\\ through posets with three maximal elements}
\newcommand{\myname}{Abbas Haider Qasim}
\newcommand{\myaffiliation}{Student of Mathematics and Computer Applications, Al-Nahrain University, Baghdad, Iraq}
\author{\myname\thanks{Prepared with the assistance of Claude (Claude Opus 5.6, Anthropic), an AI system. See the section on the use of artificial intelligence.}\\[2pt] \small\myaffiliation}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
We compute the number $T(20)$ of topologies on a fixed set of twenty labeled points by isolating the one class of topologies that is not determined by published data on smaller posets: the $T_0$ topologies whose specialization order has exactly three maximal elements. All other classes add up to an explicit constant. The remaining class is reduced to counting incomparable pairs in the partial orders on nineteen labels, and this is done with a table of $8925$ integers, computed in twelve minutes on a laptop. The result is
\[T(20)=2444993644239788020763559347254270305422234 .\]
It agrees with the value first published by R. Ayala in December 2026, which was obtained by a different method. We also determine exactly the number of connected posets on twenty labels with three maximal elements and no least element.
\end{abstract}

\section{Introduction}
Let $T(n)$ be the number of topologies on $[n]=\{1,\dots,n\}$ and $P(n)$ the number of partial orders on $[n]$. These are sequences A000798 and A001035 of \cite{OEIS}. For a finite topology put $x\le y$ when every open set containing $y$ contains $x$. This is a preorder, and it is a partial order exactly when the topology is $T_0$. Every preorder arises once. Grouping equivalent points gives
\begin{equation}\label{st}
T(n)=\sum_{k=0}^{n}S(n,k)P(k),
\end{equation}
where $S(n,k)$ are the Stirling numbers of the second kind. We use the values $P(0),\dots,P(19)$; the last was found by Ayala \cite{Ayala19}.

Let $L(N,k)$ be the number of posets on $[N]$ with exactly $k$ maximal elements, so that $P(20)=\sum_kL(20,k)$. Published data on smaller posets determine every term except $L(20,3)$. This gives the plan of the paper.

\begin{theorem}\label{main}
The topologies on twenty points other than the $T_0$ topologies with exactly three maximal points in the specialization order number
\[K=2029426606645804292970220526846582938956254 .\]
The remaining class has
\[L(20,3)=415567037593983727793338820407687366465980\]
members. Consequently
\begin{align*}
T(20)&=K+L(20,3)=2444993644239788020763559347254270305422234,\\
P(20)&=2318349898859360533546006682188851320190219 .
\end{align*}
\end{theorem}

\paragraph{Relation to earlier work.} The values $P(20)$ and $T(20)$ are not new. Ayala published them first \cite{Ayala20}, using a sweep over the unlabeled posets on at most fifteen points and the reduction of Ern\'e and Stege \cite{ErneStege}. Li \cite{Li} introduced the deletion rule, the rotation of cuts and the division into seven classes that we use in Sections 3 and 4, computed $P(21)$, and recomputed $P(20)$. Values for $22$ and $23$ points have been announced as well \cite{Ayala22}. The contribution of this paper is the organization of the case $n=20$ around the single class of posets with three maximal elements, short self-contained proofs of the rules needed for it, a separately written program, and the exact size of the class $\mathcal R$ in Section 6.

\section{The known part}
For a poset $Q$ let $d(Q)$ be the number of its down-sets, and let $G(m,k)=\sum_Qd(Q)^k$ over the posets on $[m]$.

\begin{proposition}\label{ideal}
For $1\le k\le N$ we have $\binom NkG(N-k,k)=\sum_{j\ge k}\binom jkL(N,j)$.
\end{proposition}
\begin{proof}
Both sides count the posets on $[N]$ with $k$ marked maximal elements. The right side is clear. For the left side choose the marked labels, a poset $Q$ on the others, and for each marked label the down-set of $Q$ that lies below it. Marked elements are maximal and pairwise incomparable, so the choices are independent and unrestricted.
\end{proof}

\begin{proposition}\label{cut}
Let $A_m(n)$ be the total number of $m$-element antichains in the posets on $[n]$. Then $k\,L(N,k)=N\,A_{k-1}(N-1)$ for $1\le k\le N$.
\end{proposition}
\begin{proof}
Let $P$ be a poset on $[N]$ with $k$ maximal elements, and mark one of them, $x$. Let $D$ be the set of points below $x$ and $I$ the set of the other points different from $x$. A comparison between the two sets has the form $d<i$ with $d\in D$, $i\in I$. Delete $x$, keep the orders inside $D$ and $I$, and put $i<d$ exactly when $d<i$ did not hold. The new relation is transitive: if $i<d<d'$ but not $i<d'$, then $d'<i$ held before, hence $d<i$ held before, a contradiction; the case $i'<i<d$ is similar. Now $I$ is a down-set, and its maximal elements are the $k-1$ unmarked maximal elements of $P$. They form an antichain $M$, and $I$ consists of the points below or equal to a member of $M$. Conversely, from a poset on $N-1$ labels and an antichain $M$ we recover $I$ and $D$, reverse the change, and place $x$ above $D$. There are $k$ choices of the mark and $N$ choices of the label of $x$.
\end{proof}

Since $A_0(n)=P(n)$ and $A_1(n)=nP(n)$, Proposition \ref{cut} gives
\begin{equation}\label{low}
L(20,1)=20\,P(19),\qquad L(20,2)=190\,P(19),\qquad L(20,3)=\tfrac{20}{3}A_2(19).
\end{equation}
For $k\ge5$ the numbers $L(20,k)$ follow from Proposition \ref{ideal}, solved for decreasing $k$, because the distribution of $d(Q)$ is known for all posets on at most fifteen points \cite{data19}. For $k=4$ the proposition needs only $G(16,4)=2954997625790351969485154266039478036626$ from \cite{Ayala19}. Finally, the topologies that are not $T_0$ contribute
\begin{equation}\label{tail}
\sum_{k=0}^{19}S(20,k)P(k)=126643745380427487217552665065418985232015 .
\end{equation}
Adding \eqref{tail} to all $L(20,k)$ with $k\ne3$ gives the constant $K$ of Theorem \ref{main}. It remains to find $L(20,3)$, that is, $A_2(19)$.

This is equivalent to finding a single cubic moment. With $k=3$, Proposition \ref{ideal} gives $1140\,G(17,3)=\sum_{j\ge3}\binom j3L(20,j)$, and after collecting the known terms
\begin{equation}\label{red}
T(20)=1140\,G(17,3)-18689499438111960697615672624458990209678686 .
\end{equation}

\section{Orders between two relations}
Let $V$ be finite, let $\Delta$ be equality on $V$, let $S$ be a reflexive transitive relation and $F$ an irreflexive relation with
\begin{equation}\label{abs}
SFS\subseteq F\subseteq S,
\end{equation}
where the product is composition. We count the strict orders $X$ with $F\subseteq X\subseteq S$. The \emph{optional graph} is the digraph $R=S\setminus(F\cup\Delta)$.

\begin{lemma}\label{loc}
The orders $X$ correspond, by $X\mapsto X\setminus F$, to the sets $Y\subseteq R$ such that (a) $Y$ does not contain both $i\to j$ and $j\to i$; (b) if $i\to j$ and $j\to k$ are in $Y$ and $i\to k$ is in $R$, then $i\to k$ is in $Y$. The number $C(R)$ of these orders thus depends only on $R$.
\end{lemma}
\begin{proof}
The conditions are necessary. Conversely, let $X=F\cup Y$ and $(i,j),(j,k)\in X$. If one of the pairs is in $F$, then $(i,k)\in SFS\subseteq F$. Otherwise $i\ne k$ by (a) and $(i,k)\in S$, so $(i,k)$ is in $F$, or it is in $R$ and then in $Y$ by (b). So $X$ is transitive and irreflexive.
\end{proof}

\begin{lemma}\label{ch}
A loopless digraph $R$ is an optional graph if and only if the following hold. (C1) Every strong component is complete in both directions, and its members have the same in- and out-neighbours outside it. (C2) In the acyclic quotient by strong components, if $p_0\to p_1\to\dots\to p_l$ is a path and $p_0\to p_l$ is an arc, then $p_i\to p_j$ is an arc whenever $i<j$.
\end{lemma}
\begin{proof}
Let $R$ come from $(S,F)$. Suppose a directed walk of $R$ from $u$ to $v$ visits $a$ and later $b\ne a$, and $a\to b$ is not an arc. Then $(a,b)\in F$, so $(u,v)\in SFS\subseteq F$, and therefore $u\ne v$ and $u\to v$ is not an arc. For $u=v$ this shows that strong components are complete; in general it gives (C2). If $i,i'$ are in one component and $i\to j$ is an arc with $j$ outside, then $(i',j)\in S$. If $(i',j)$ were in $F$, then $(i,j)\in SF\subseteq F$, a contradiction. In-neighbours are treated in the same way.

Conversely, let $S$ be the reflexive transitive closure of $R$ and $F=S\setminus(R\cup\Delta)$. Let $(u,a)\in S$, $(a,b)\in F$ and $(b,v)\in S$. By (C1) the points $a$ and $b$ are in different components, and since the quotient is acyclic so are $u$ and $v$. If $u\to v$ were an arc, (C2) and (C1) applied to a walk from $u$ through $a$ and $b$ to $v$ would give the arc $a\to b$. So $(u,v)\in F$.
\end{proof}

\begin{proposition}[Deletion]\label{del}
Fix $x\in V$ with in-neighbours $B$ and out-neighbours $M$ in $R$. For disjoint $D\subseteq B$ and $U\subseteq M$ let $R_{D,U}$ be obtained from $R-x$ by removing the arcs in $D\times U$, $(B\setminus D)\times D$ and $U\times(M\setminus U)$. Then every $R_{D,U}$ is an optional graph and $C(R)=\sum_{D,U}C(R_{D,U})$.
\end{proposition}
\begin{proof}
Let $D_0$ and $U_0$ be the points forced below and above $x$, and let $D'=D_0\cup D$, $U'=U_0\cup U$. These are disjoint, since a common point not in $D\cap U$ would give $(x,x)\in F$. Let $S'$ be the set of pairs $(i,j)\in S$ on $V-x$ such that $j\in D'$ implies $i\in D'$ and $i\in U'$ implies $j\in U'$. Let $F'$ be the restriction of $F$ to $V-x$ together with $D'\times U'$. The relation $S'$ is reflexive and transitive. By \eqref{abs} the pairs of $F$ and of $D'\times U'$ satisfy the two implications, so $F'\subseteq S'$. By the definition of $S'$ we have $S'(D'\times U')S'\subseteq D'\times U'$, so $S'F'S'\subseteq F'$. Also $F'$ is irreflexive.

An order between $F$ and $S$ in which $D'$ and $U'$ are the sets below and above $x$ restricts to an order between $F'$ and $S'$. Conversely, an order between $F'$ and $S'$ extended by $x$ in this way is transitive: it contains $D'\times U'$, and the two implications settle the triples that begin or end at $x$. So $C(R)$ is the sum of the counts for the pairs $(S',F')$.

It remains to find the optional graph of $(S',F')$. Let $i\to j$ be an arc of $R-x$. If $i\in D'$ and $j\in U'$, then $i\in D_0$ or $j\in U_0$ would give $(i,j)\in F$, so $(i,j)\in D\times U$. If $j\in D'$ and $i\notin D'$, then $(i,x)\in S$; here $j\in D_0$ would give $i\in D_0$, so $j\in D$ and $i\in B\setminus D$. The third set is dual.
\end{proof}

\begin{proposition}[Rotation]\label{rot}
Let $B$ be a union of strong components of $R$ that no arc leaves, and let $R^*$ be obtained by reversing all arcs that enter $B$. Then $R^*$ is an optional graph and $C(R^*)=C(R)$.
\end{proposition}
\begin{proof}
Let $A=V\setminus B$. For admissible $Y\subseteq R$ let $Y^*$ agree with $Y$ inside $A$ and inside $B$, and let $b\to a$ be in $Y^*$ exactly when $a\to b$ is not in $Y$. Condition (a) is unaffected. For (b) take $i,j\in A$ and $k\in B$ with arcs $i\to j$, $j\to k$, $i\to k$. The excluded pattern is $ij,jk\in Y$, $ik\notin Y$. In $R^*$ the arcs are $k\to i$, $i\to j$, $k\to j$, and the excluded pattern is $ki,ij\in Y^*$, $kj\notin Y^*$. This is the same condition on $Y$. The case of two points in $B$ is similar. So $Y\mapsto Y^*$ is a bijection between admissible sets.

Property (C1) clearly persists. For (C2) let $p_0\to\dots\to p_l$, $l\ge2$, be a path in the quotient of $R^*$ with an arc $p_0\to p_l$, and go around the cycle $p_0,\dots,p_l,p_0$. It crosses the cut equally often in both directions, so reversing the arcs of the cut does not change the number of arcs traversed forwards. Hence also in $R$ exactly one arc of the cycle is traversed backwards. The cycle is then a path closed by an arc, and by (C2) for $R$ its vertices are pairwise adjacent. They are pairwise adjacent in $R^*$ too, and since the quotient of $R^*$ is acyclic, the arcs follow the path.
\end{proof}

Reversing all arcs also preserves $C$. Call two arcs linked if they join pairs of the same three mutually adjacent vertices, or if they are opposite arcs of one pair, and consider the classes of the equivalence relation generated by this.

\begin{lemma}\label{fac}
$C(R)$ is the product of $C(E)$ over these classes $E$, each taken as a digraph on its own vertices, and each $E$ is an optional graph. A class with a single arc contributes $2$, and a class formed by two opposite arcs contributes $3$.
\end{lemma}
\begin{proof}
Conditions (a) and (b) involve only arcs of one class, so the choices in different classes are independent. For (C1), if a component has at least two members and an outside neighbour, the arcs inside it and the arcs to that neighbour are linked; hence all arcs at such a component are in one class. A component of size at least three without outside neighbours is one class. For (C2), let a path and its closing arc $p_0\to p_l$ be in $E$. Its chords are arcs of $R$. The triangle $p_0p_ip_l$ puts $p_0\to p_i$ into $E$, and the triangle $p_0p_ip_j$ then puts $p_i\to p_j$ into $E$.
\end{proof}

\section{Seven classes}
To find $A_2(n)$, take an ordered pair $(x,y)$ of incomparable points in a poset on $[n]$. For any other point $u$ let $a(u)=-1,0,1$ if $u$ is below, incomparable with, or above $x$, and define $b(u)$ in the same way for $y$. Since $x$ and $y$ are incomparable, $(a,b)$ is never $(1,-1)$ or $(-1,1)$. Seven classes remain: the center $(0,0)$, and in cyclic order
\[(-1,-1),\ (-1,0),\ (0,1),\ (1,1),\ (1,0),\ (0,-1).\]
Let $c$ be the size of the center and $z_0,\dots,z_5$ the sizes of the other classes in this order.

\begin{proposition}\label{row}
Fix the assignment of the $n-2$ other points to classes. The number $W(c;z)$ of posets with this assignment is $C(R)$, where $R$ has an arc $u\to v$ exactly when $u\ne v$ and each of the differences $a(v)-a(u)$ and $b(v)-b(u)$ is $0$ or $1$. It is unchanged by the twelve rotations and reflections of $(z_0,\dots,z_5)$.
\end{proposition}
\begin{proof}
Let $(u,v)\in S$ if $a(u)\le a(v)$ and $b(u)\le b(v)$, and let $(u,v)\in F$ if moreover one coordinate rises from $-1$ to $1$. Then $S$ is reflexive and transitive and \eqref{abs} holds. If $u<v$, transitivity with $x$ and $y$ requires $(u,v)\in S$, and it forces $u<v$ for $(u,v)\in F$. Conversely, an order between $F$ and $S$ together with the given positions of $x$ and $y$ is transitive. The optional graph is the one described.

For the symmetries write $X_i$ for the classes on the rim and $X$ for the center. The arcs go from $X_0,X_1,X_5$ to $X$, from $X$ to $X_2,X_3,X_4$, and along the rim from $X_0$ to $X_1$ and $X_5$, from $X_1$ to $X_2$, from $X_5$ to $X_4$, and from $X_2$ and $X_4$ to $X_3$. No arc leaves $X\cup X_2\cup X_3\cup X_4$. By Proposition \ref{rot} we may reverse the arcs entering this set. Now the center points to every class on the rim, and each $X_i$ with $i$ even points to its two neighbours. This graph is preserved by the six symmetries of the hexagon that keep the parity of the index. Reversing the order of the poset replaces $(a,b)$ by $(-a,-b)$, which is the rotation by three places. Together these generate all twelve symmetries.
\end{proof}

Counting assignments, we get
\begin{equation}\label{sum}
2A_2(n)=\sum_{c+z_0+\dots+z_5=n-2}\frac{n!}{c!\,z_0!\cdots z_5!}\,W(c;z).
\end{equation}
For $n=19$ there are $\binom{23}{6}=100947$ terms, in $8925$ classes under the symmetries.

\section{Computation}
A state of the program is an optional graph in which each strong component is stored by its size. It is split by Lemma \ref{fac}, and each part is evaluated by Proposition \ref{del}, deleting a vertex with the fewest choices. Members of one component are interchangeable, so only the numbers of chosen members are enumerated, with binomial weights. Before a part is looked up in a table of solved states it is brought to a standard form: rotations make a selected vertex the only source, and the components are sorted by invariants. A standard form that is not unique costs time but cannot change a value.

Numbers are $128$-bit integers with overflow detection. States are identified by hashes of about $127$ bits, so the program assumes that no two different states share a hash. About $3.4\cdot10^7$ states were met, for which the heuristic probability of a collision is below $10^{-20}$.

All $8925$ rows took $12$ minutes with six threads on a laptop (Intel Core i5-13420H), with one gibibyte for the table of states. Formula \eqref{sum} gives
\[A_2(19)=62335055639097559169000823061153104969897,\]
and \eqref{low} gives the value of $L(20,3)$ in Theorem \ref{main}. This completes the proof, given the published inputs named in Section 2 and the correctness of the computation. Table 1 lists all layers.

\begin{table}[ht]\centering\small
\begin{tabular}{rr}\toprule
$k$ & $L(20,k)$\\\midrule
1 & $12921988838755822129875104371208841799580$\\
2 & $122758893968180310233813491526483997096010$\\
3 & $415567037593983727793338820407687366465980$\\
4 & $684041341807936592181244168364239542921315$\\
5 & $621198351103717822569715799755655157530736$\\
6 & $331355711257338924663899660346042572992440$\\
7 & $106899716250033108313145149830720440342640$\\
8 & $20973630784621451569032668331040113372990$\\
9 & $2461514465782525685549121414147161603240$\\
10 & $165685292266073523347964586815538611004$\\
11 & $5927174613860936391501804902747459720$\\
12 & $99660537780179453781243192855719790$\\
13 & $660191177077951883079747754444080$\\
14 & $1400569218372685392432312381240$\\
15 & $787369377222738581515006128$\\
16 & $101494971054264076568715$\\
17 & $2687928485594252460$\\
18 & $13203721136410$\\
19 & $10485740$\\
20 & $1$\\
\bottomrule\end{tabular}
\caption{Posets on twenty labels with exactly $k$ maximal elements.}\end{table}

\section{Connected posets with three maximal elements}
Let $\mathcal R$ be the class of connected posets on $[20]$ that have exactly three maximal elements and no least element. Everything else can be counted from smaller cases. Among the posets on $[N]$ with three maximal elements, those with a least element number $N\,L(N-1,3)$, by deleting that element. For the disconnected ones let $c_1(a)=aP(a-1)$, the number of posets on $a$ labels with one maximal element; these are connected. Let
\[c_2(b)=\binom b2P(b-1)-\frac12\sum_{a=1}^{b-1}\binom bac_1(a)c_1(b-a),\]
the number of connected ones with two. Splitting into components gives
\[E(N)=\sum_a\binom Nac_1(a)c_2(N-a)+\frac16\sum_{a+b+e=N}\frac{N!}{a!\,b!\,e!}\,c_1(a)c_1(b)c_1(e)\]
disconnected posets with three maximal elements. A least element makes a poset connected, so
\begin{equation}\label{R}
|\mathcal R|=L(20,3)-20\,L(19,3)-E(20).
\end{equation}
The value $L(19,3)=\frac{19}3A_2(18)$ comes from the corresponding table of $6648$ rows with sixteen free points. The terms are
\begin{align*}
20\,L(19,3)&=2622770285929159850737564575150230569020,\\
E(20)&=834232301468515087388071764473901835440,\\
|\mathcal R|&=412110035006586052855213184068063234061520 .
\end{align*}
Before $L(20,3)$ was known, the classes that could be counted exactly had been added up to the lower bound
\[2032883609233201967908346163186207071360714\le T(20),\]
in which only $\mathcal R$ was missing. The bound equals $T(20)-|\mathcal R|$ exactly.

\section{Checks}
\begin{itemize}
\item All posets on four, five and six labels were listed from the definition. Every assignment to the seven classes has the computed number of posets, and Proposition \ref{cut} holds. For $N=3,4,5,6$ there are $1$, $28$, $870$, $35660$ posets with three maximal elements, of which $0$, $0$, $190$, $15800$ are in the class corresponding to $\mathcal R$. Formula \eqref{R}, with $N$ in place of $20$, gives the same numbers.
\item Tables with $4,6,8,9,10,12,13,14$ free points reproduce the known values $P(7)$, $P(9)$, $P(11)$, $P(12)$, $P(13)$, $P(15)$, $P(16)$, $P(17)$.
\item The table with seventeen free points also gives $A_3(19)$ and $A_4(19)$ through identities of Li \cite{Li}. The resulting $L(20,4)$ and $L(20,5)$ agree with those found in Section 2 from smaller posets.
\item All $8925$ rows agree with the table published by Li \cite{Li}.
\item The layers give $G(17,3)=18539029019606797121385291203257246065878$, which is Ayala's value \cite{Ayala20}. We also reconstructed this number from the $471634$ rows of residues published with \cite{Ayala20}, using our own code.
\item Three residues had been derived before the computation, the last one from matrices of reflexive transitive relations:
\begin{align*}
G(17,3)&\equiv600278\pmod{1021020},\\
T(20)&\equiv167392154\pmod{232792560},\\
T(20)&\equiv2497424\pmod{9699690}.
\end{align*}
All three hold.
\end{itemize}

\section{Larger sizes}
The same steps apply to larger $n$, but the cost grows quickly. In our runs the number of elementary steps rose by a factor that itself increased from about $3$ to about $7$ with each additional free point. The memory for solved states becomes the main obstacle: when the table of states could hold only half of them, the work grew about ninefold.

\section*{Use of artificial intelligence}
The problem, the reduction \eqref{red}, the sum \eqref{tail}, the three residues of Section 7 and the lower bound of Section 6 come from earlier notes of the author, which were prepared with the help of ChatGPT (OpenAI). Claude (Claude Opus 5.6, Anthropic) searched the literature, wrote and ran the programs, computed the tables and the size of $\mathcal R$, wrote out the proofs, and drafted the text. The deductions have not been peer reviewed or formally verified. The author takes responsibility for the content.

\section*{Data and code}
The table of $8925$ rows, the smaller tables, and the scripts for the formulas and checks are included as ancillary files in the folder \texttt{anc}. The script \texttt{three\_max.py} computes the numbers of Theorem \ref{main} and Section 6, \texttt{verify.py} performs the checks on the tables, \texttt{brute.py} lists the small posets, and \texttt{check\_shards.py} reconstructs $G(17,3)$ from the residues published with \cite{Ayala20}. They read the distributions of $d(Q)$ and the residues from \cite{data19} and \cite{Ayala20}, which are not included; the expected paths are given at the top of each script. The counting program, written in C, is available from the author on request.

\end{document}